\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,etoolbox}
\usepackage[colorlinks=true,allcolors=blue!45!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Omitting Laurent powers on Jordan curves},pdfauthor={Christopher D. Long}}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathcal H^1}
\newcommand{\G}{\Gamma}
\newcommand{\om}{\omega}
\newcommand{\dd}{\,d}
\newcommand{\norm}[1]{\left\Vert #1\right\Vert}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\title{Omitting Laurent powers on Jordan curves}
\author{Christopher D. Long}
\date{24 December 2026}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
For a Jordan curve surrounding the origin we characterize when infinitely many Laurent powers can be omitted without losing uniform density. The criterion is that every nonzero polynomial have infinite integral in absolute value against length on the curve. We then fix the omitted set before choosing the curve. On the class of curves for which the length condition holds locally at a point of strictly intermediate modulus, a set works on every curve precisely when it has zero upper symmetric density. Without the modulus condition only finite sets work universally. The converse uses a smooth power series supported on a prescribed set of positive upper density, flat at one boundary point and holomorphically continuable across a separate arc.
\end{abstract}
\section{Two questions about omissions}\label{sc1}
Korevaar's Problem 7.18 in Hayman and Lingham \cite{HL} asks when some infinite collection of Laurent powers may be discarded. An additional question arises if the exponents are specified in advance. For example, when is it safe to remove all the positive squares? The distinction is substantial. Even when a curve allows a deletion of upper density one, it may fail to allow the squares.

Let $\G$ be a Jordan curve surrounding $0$. Say that $D\subset\Z$ is \emph{removable on $\G$} if the complex linear span of $\{z^n:n\in\Z\setminus D\}$ is dense in $C(\G)$ in the uniform norm. Write $r_-=\min_\G|z|$, $r_+=\max_\G|z|$. Allow infinite values of length throughout. Consider the local condition at $a\in\G$
\begin{equation*}\tag{W}\label{condW}
 \int_{\G\cap B(a,s)} |z-a|^m\dd\HH(z)=\infty
 \quad\text{for every }s>0\text{ and integer }m\ge0.
\end{equation*}
Here $\HH$ denotes one-dimensional Hausdorff measure, with the usual length normalization.

\begin{thm}[Existence]\label{exist}
The following four conditions are equivalent.
\begin{enumerate}
\setlength\itemsep{0pt}
\item Some infinite $D$ is removable on $\G$.
\item Every finite $D$ is removable on $\G$.
\item $\int_\G |P|\dd\HH=\infty$ for every nonzero polynomial $P$.
\item Some $a\in\G$ satisfies \eqref{condW}.
\end{enumerate}
When these conditions hold, every infinite subset of $\Z$ contains an infinite removable subset. One can also choose a removable set of upper symmetric density one.
\end{thm}

The order of the quantifiers changes in the next theorem. Write $\mathcal W$ for the curves satisfying the four equivalent conditions, and $\mathcal W_*$ for those having a point $a$ satisfying \eqref{condW} with $r_-<|a|<r_+$.
\begin{thm}[Prescribed omissions]\label{main}
For $D\subset\Z$ put
\[
 \overline d(D)=\limsup_{N\to\infty}
 \frac{\#(D\cap[-N,N])}{2N+1}.
\]
Then the following equivalences hold.
\begin{align*}
 D\text{ is removable on every }\G\in\mathcal W_* &\iff \overline d(D)=0,\\
 D\text{ is removable on every }\G\in\mathcal W &\iff D\text{ is finite}.
\end{align*}
In both converses a counterexample can be chosen to be a continuous positive radial graph, locally rectifiable except at one point.
\end{thm}

\paragraph{Earlier work.}
Full Laurent density is due to Walsh \cite{Walsh}. Wermer \cite{Wermer} treated the omission of one power. Korevaar and Pfluger \cite[Theorem 2 and Section 5]{KP} give a distance formula and geometric criteria for finite omissions. See also the subsequent paper of Korevaar and Alexander \cite{KA} on approximation on wild Jordan curves. The case of a Cauchy transform with constant jump and related questions on more general boundaries are treated in \cite[Section 3]{Pietz} and \cite{Wang}.

We include the finite calculation to make the argument independent of the precise form of the earlier criteria. We make no claim of priority for the finite theory or its elementary consequences, nor do we claim that the existence characterization is the first answer to Problem 7.18. Once the finite obstruction is known, Theorem~\ref{exist} follows by linear algebra, compactness and a diagonal argument. Our main focus is Theorem~\ref{main}.

\paragraph{Method.}
Section~\ref{sc2} bounds the length integral of a holomorphic jump of a Cauchy transform, even on curves of positive area. Sections~\ref{sc3} and~\ref{sc4} use it to treat finite deletions and the positive results for infinite deletions. Fabry's gap theorem forces both Laurent series to converge throughout the open annulus of intermediate moduli when the deleted set has density zero. For the converse, the classical result of P\'olya permits continuation across an arc for suitable series supported on sets of positive upper density \cite{Polya,EoM}. We need in addition a zero of infinite order on the circle. Section~\ref{sc5} constructs both properties together. Section~\ref{sc6} turns the series into a measure on a curve with long oscillating arcs.

\section{A local estimate for the Cauchy transform}\label{sc2}
For a finite complex measure $\mu$ on $\G$ put $H(w)=\int_\G(w-\zeta)^{-1}\dd\mu(\zeta)$ off $\G$. The following argument also covers curves of positive planar area.

\begin{lem}\label{jump}
Suppose $U$ is open and $H$ agrees on the portions of $U$ exterior and interior to $\G$ with holomorphic functions $H_o,H_i$ on $U$, respectively. With $J=H_o-H_i$,
\[
 \int_{\G\cap U}|J|\dd\HH\le C\norm{\mu}
\]
for an absolute $C$, where $\norm{\mu}=|\mu|(\G)$.
\end{lem}
\begin{proof}
Fix $a\in\G\cap U$ and $r>0$ small enough that $\overline B(a,3r)\subset U$. On each side take a compact simple polygonal arc $K\subset B(a,r)$ of diameter at least $r/3$. Indeed each side contains points within $r/8$ of $a$ and a path to distance $3r/4$. Truncate a simple polygonal path at its first crossing of that circle. This works uniformly on compact subsets for small $r$, since each domain has positive diameter.

The complement of a simple polygonal arc in the sphere is simply connected. In coordinates $u=(w-a)/r$, map the complement in the sphere of the rescaled arc conformally onto the unit disk, taking infinity to zero. Write its map as
$f(u)=A/u+B/u^2+\cdots$. We have $|A|,|B|\le1$ by Cauchy's estimate, and $|A|\ge1/12$. Indeed for two points $p,q$ realizing the rescaled diameter the univalent function $1/(f^{-1}(v)-p)$ on the disk has derivative $1/A$ at zero and omits $1/(q-p)$. Apply Koebe's quarter theorem. Consequently
\[
 G_K(w)= f(u)/A-B f(u)^2/A^3
   = u^{-1}+O(|u|^{-3})\qquad (|u|\ge2)
\]
is bounded by an absolute constant off $K$, with uniform remainder by the Laurent coefficient bounds.

Integrate on the positively oriented boundary of a small smooth neighborhood of $K$ compactly contained in its side and in $B(a,r)$. The exterior Cauchy formula and Fubini give
\[
 -\int G_K\dd\mu
 =\frac1{2\pi i}\oint G_K(w)H(w)\,dw
 =\frac1{2\pi i}\int_{|w-a|=2r}G_K(w)H_s(w)\,dw
 =rH_s(a)+O(r^2).
\]
The minus sign comes from the pole at $w=\zeta$ outside the small contour, since $G_K(w)/(w-\zeta)=O(|w|^{-2})$ at infinity. Here $s=o$ or $i$. The second equality uses the extension on the full disk. The integral of $G_K$ alone, divided by $2\pi i$, is $r$. Replacing $H_s(w)$ by $H_s(a)$ therefore gives the stated error by a derivative bound uniform on compact subsets of $U$. In the difference of the two test functions the leading terms cancel. Each quadratic term has already been removed. Subtracting gives
\begin{equation}\label{local}
 r|J(a)|\le C\int\min\{1,(r/|\zeta-a|)^3\}\dd|\mu|(\zeta)+O(r^2).
\end{equation}
For compact $E\subset\G\cap U$ with $|J|\ge t>0$, absorb the error into $rt/2$ for sufficiently small $r$. Sum over a maximal $r$-separated subset of $E$. The sum of the kernels is uniformly bounded by planar packing, since the dyadic annuli contribute $O(2^{2j}2^{-3j})$. It tends to zero off $E$ since there are $O_E(r^{-2})$ centers. If $M_r$ is the number of centers and $S_r$ the sum of the kernels, balls of radius $2r$ give
\[
 t\HH_{4r}(E)\le 4tr M_r\le C\int S_r\dd|\mu|,
\]
where the subscript permits sets of diameter at most $4r$. On $E$ use the uniform bound and off $E$ use dominated convergence. Letting $r$ decrease to zero yields $t\HH(E)\le C|\mu|(E)$. Apply this on the closed layers $2^k\le|J|\le2^{k+1}$ in a compact exhaustion of $\G\cap U$ and sum using overlap at most two.
\end{proof}

\section{Moments and finite obstructions}\label{sc3}
Write $b_n=\int_\G z^n\dd\mu$ for all $n\in\Z$. By Hahn--Banach and the representation theorem for $C(\G)^*$, a set $D$ fails to be removable exactly when a nonzero $\mu$ exists with $b_n=0$ off $D$. Its transform has expansions
\begin{equation}\label{mom}
 H_o(w)=\sum_{n\ge0} b_n w^{-n-1}\quad (|w|>r_+),\qquad
 H_i(w)=-\sum_{n<0} b_n w^{-n-1}\quad (|w|<r_-).
\end{equation}

\noindent\textbf{Uniqueness.} We include a proof of the full Laurent density theorem of Walsh \cite{Walsh}. If all $b_n=0$, then $H=0$ off $\G$ by connectedness of each side. The same integral defines $H$ locally in $L^1$ by Fubini, and $\bar\partial H=\pi\mu$ distributionally. At almost every $a\in\G$ for planar area, $a$ is a Lebesgue point of $H$ and $|\mu|(B(a,3r))=O_a(r^2)$ by differentiation of measures. Take $G_K$ from Section~\ref{sc2} and a smooth cutoff $\chi$ equal to one on $B(a,2r)$, supported in $B(a,3r)$ with gradient $O(1/r)$. Then
\[
 \int\chi G_K\dd\mu=-\pi^{-1}\int H G_K\bar\partial\chi\dd A
 =rH(a)+o(r).
\]
For the distributional identity multiply $\chi G_K$ by a smooth function zero near $K$ and one off a slightly larger neighborhood compactly contained in the same side. The extra derivative term integrates to zero since $H=0$ there, and $\mu$ is supported on $\G$. Replacing $H$ by $H(a)$ on the annulus costs at most $Cr^{-1}\int_{B(a,3r)}|H-H(a)|\dd A=o(r)$, and Green's formula there gives $-\int G_K\bar\partial\chi\dd A=\pi r$ by the leading Laurent term. The left side is $O_a(r^2)$. Thus $H=0$ almost everywhere and $\mu=0$.

\begin{prop}\label{finite}
For finite $D$, failure of removability is equivalent to the existence of a nonzero Laurent polynomial $Q=\sum_{n\in D}c_n z^{-n-1}$ with $\int_\G|Q|\dd\HH<\infty$.
\end{prop}
\begin{proof}
For a nonzero annihilator the expansions \eqref{mom} extend to $\C\setminus\{0\}$ and agree with $H$ on the respective sides by the identity theorem. Their difference is nonzero by uniqueness. Lemma~\ref{jump} gives integrability.

Conversely orient $\G$ positively. Off the finitely many zeros of $Q$ on $\G$ each compact subarc has finite length. There define $d\mu=Q(z)\,dz/(2\pi i)$ and give the exceptional points zero mass. The variation is finite. For each integer $n$, the differential $z^nQ(z)\,dz$ has a primitive in the logarithmic coordinate $z=e^v$, consisting of exponential terms and $c_n v$, with $c_n=0$ outside $D$. Lift a traversal continuously to $v$. Integrate first on compact rectifiable pieces, then pass to the endpoints by absolute convergence and continuity of the primitive. The increments telescope to $2\pi i c_n$ since the lift changes by $2\pi i$. Thus $b_n=c_n$.
\end{proof}

\noindent\textbf{An exact distance formula.}
For finite $D$ and $j\in D$, the distance of $z^j$ to the retained span equals
\[
 \sup\left\{|c_j|:\ Q=\sum_{n\in D}c_nz^{-n-1},\
                \int_\G |Q|\dd\HH\le 2\pi\right\}.
\]
Indeed the constructed measure is the only one with its moments by uniqueness. The measure is defined by summing along countably many disjoint rectifiable pieces, ignoring endpoints of zero mass. Its norm is $(2\pi)^{-1}\int|Q|\dd\HH$, since the tangent has unit modulus almost everywhere on the rectifiable pieces. Apply norm duality for distance to a subspace. This recovers the type of finite result treated in \cite{KP}.

\section{From finite omissions to prescribed infinite sets}\label{sc4}
\begin{proof}[Proof of Theorem~\ref{exist}]
Let $k$ be the least degree of a nonzero polynomial with finite weighted length, or $\infty$ if none exists. If $k<\infty$, fix a minimizing $P$. Given any $k+1$ deleted indices, impose on the corresponding Laurent sum $Q$ the vanishing orders of $P$ at its roots on $\G$. There are at most $k$ homogeneous linear conditions on $k+1$ coefficients. A nonzero solution has $|Q|\le C|P|$ on $\G$. Proposition~\ref{finite} rules out that deletion and all larger deletions. Conversely any $k$ consecutive deletions are allowed, since multiplication by a suitable monomial would turn an obstruction into a polynomial of degree $<k$ with finite weighted length. For $k=0$ use full Laurent density. Thus $k$ is the exact finite maximum when it exists.

If $k=\infty$, clearing powers of $z$ in Proposition~\ref{finite} shows that all finite deletions are allowed. The equivalence of $k=\infty$ with the local condition follows by compactness. At a point satisfying \eqref{condW} factor any polynomial into a power of $z-a$ times a locally nonvanishing factor. Conversely, if \eqref{condW} fails everywhere, take a finite cover by balls $B(a_j,s_j)$ with finite local integrals of $|z-a_j|^{m_j}$. The product of these powers has finite integral since the remaining factors are bounded on each ball.

Finally assume all finite deletions are allowed. Choose a countable dense sequence of targets in $C(\G)$ with each target repeated infinitely often. At stage $j$ add to the deletions a fresh index from a specified infinite pool, avoiding the finitely many indices used by all previous approximants. Approximate the $j$th target to $2^{-j}$ by a Laurent polynomial avoiding all deletions so far. Every approximant survives, proving density. To obtain upper density one instead, take a radius $M_j$ enclosing all prior supports and deletions and delete $M_j<|n|\le N_j$ with $N_j>j(M_j+1)$ before approximating. The proportions at $N_j$ tend to one.
\end{proof}

\begin{proof}[Proof of the zero-density assertion in Theorem~\ref{main}]
Let $\overline d(D)=0$ and suppose an annihilator $\mu\ne0$ exists. The two power series in \eqref{mom}, in variables $1/w$ and $w$ respectively, have supports of density zero. By Fabry's theorem \cite{Fabry}, if either has finite radius then its convergence circle is a natural boundary.

The interior series must converge throughout $|w|<r_+$. Otherwise the interior domain contains a path from $0$ to a point beyond its convergence circle, since points of the domain approach a point of modulus $r_+$. Along the path up to the first hit, $H$ continues the series and is holomorphic at the hit, a contradiction. Apply the same argument after inversion in the exterior, starting at infinity, to get convergence throughout $|w|>r_-$. The series agree with $H$ on their respective domains by connectedness. All points of the interior have modulus below $r_+$, and all exterior points have modulus above $r_-$. On $r_-<|w|<r_+$ the difference of the two series is holomorphic and nonzero as a function by uniqueness of Laurent coefficients and Section~\ref{sc3}. Its order at the given point $a$ is finite, possibly zero. Lemma~\ref{jump} contradicts \eqref{condW} there.
\end{proof}

\noindent\textbf{One-sided refinement.}
If $D$ has density zero and is bounded below, $H_i$ is a polynomial. The difference is then holomorphic throughout $|w|>r_-$. Hence a point satisfying \eqref{condW} anywhere with $|a|>r_-$ suffices, even at a maximum. If $D$ is bounded above, the dual condition is $|a|<r_+$. The examples in Section~\ref{sc6} show why the opposite extremum needs care.

\noindent\textbf{Simultaneous choices.}
For any countable collection of curves satisfying Theorem~\ref{exist}, a common deletion of upper density one works. Interleave the countably many target lists in the block construction and protect every earlier support, regardless of its curve.

\section{Flat series with restricted exponents}\label{sc5}
\begin{lem}\label{flat}
For every infinite $S\subset\{1,2,\ldots\}$ there exists a nonzero series $f(z)=\sum_{n\in S}b_n z^n$ with
\begin{equation}\label{flatmom}
 \sum |b_n|n^k<\infty,\qquad \sum b_n n^k=0 \qquad(k=0,1,\ldots).
\end{equation}
If $S$ has positive upper density, $f$ can also be chosen to extend holomorphically through an open arc of the unit circle away from $1$.
\end{lem}
\begin{proof}
Start with one monomial in $S$. At step $m=0,1,\ldots$ add a polynomial on fresh, larger indices to cancel the current $m$th moment, preserving all lower moments. We construct blocks with $m$th moment one and lower moments zero, with arbitrarily small $\sum|b_n|n^k$ for all $k<m$. After multiplication by the required scalar choose these sums at most $2^{-m}$. This proves \eqref{flatmom} by convergence of every fixed weighted sum, and the initial coefficient survives.

For unrestricted infinite $S$, choose $m+1$ large indices $n_0<\cdots<n_m$ with successive ratios at least two. Use coefficients $\prod_{j\ne i}(n_i-n_j)^{-1}$ at $n_i$. The moment identities follow by taking leading coefficients in Lagrange interpolation. Each absolute coefficient is at most $2^m n_i^{-m}$, as required.

\medskip\noindent\emph{Adding analytic continuation.} Write $d=\limsup_N\#(S\cap[1,N])/N>0$. We may take $c=d/4$ and $\eta=d/12$. In particular we have constants $c,\eta>0$ so that for arbitrarily large $N$ the sets $E_N=S\cap[cN,N]$ have size at least $3\eta N$. In the coefficient space on $E_N$ with its Euclidean norm, polynomials vanishing to order at least $\lfloor\eta N\rfloor$ at $1$ form a subspace $V_N$ of dimension at least $2\eta N$. For normalized circle measure the squared norm of evaluation at $\om$ on $V_N$ has integral $\dim V_N$, by Parseval on an orthonormal basis, and is at most $N$. Thus it is at least $\eta N$ on sets of measure at least $\eta$. Indeed, if $A_N$ denotes that set, then $2\eta N\le\eta N+N|A_N|$. Each tail union has measure at least $\eta$, so $\limsup A_N$ contains a fixed $\om\ne1$. On this subsequence take $P_N\in V_N$ with $P_N(\om)=1$ and coefficient $\ell^2$ norm at most $(\eta N)^{-1/2}$.

Write $P_N(\om z)=\sum a_n z^n$. The measures $\nu_N=\sum a_n\delta_{n/N}$ have mass one and variation bounded by $\eta^{-1/2}$. By weak-star compactness and separability, pass to a subsequence converging weakly to $\nu$ on $[c,1]$. It has an $L^2$ density since for continuous $h$,
\[
 |\nu_N(h)|\le \eta^{-1/2}\left(N^{-1}\sum_{n=1}^N |h(n/N)|^2\right)^{1/2}
\]
where $h$ may be extended by zero outside $[c,1]$ for the Riemann sum. Passing to the limit gives $|\nu(h)|\le\eta^{-1/2}\norm{h}_{L^2[c,1]}$. In particular $\nu$ has infinite support since its mass is one.

For fixed $m$, the functionals $p\mapsto\int x^k p(x)\dd\nu$ on polynomials, $0\le k\le m$, are independent. A dependence would give a nonzero polynomial $q$ with $\int p q\dd\nu=0$ for every polynomial $p$. By uniform polynomial approximation on $[c,1]$ this implies $q\nu=0$, impossible for a measure of infinite support. This argument uses no positivity of the complex measure $\nu$. Choose $m+1$ test polynomials giving an invertible matrix. For large $N$ the matrices for $\nu_N$ are also invertible with bounded inverses. Hence a combination $p_N$ of the tests with bounded coefficients satisfies $\int x^k p_N(x)\dd\nu_N=\delta_{km}$ for $0\le k\le m$.

The required block is
\[
 B_{m,N}(z)=N^{-m}\sum_{n\in E_N}a_n p_N(n/N) z^n .
\]
Its $k$th moment for $k\le m$ is $N^{k-m}\delta_{km}$, and its absolute $k$th sum is $O_m(N^{k-m})$. Moreover it is $N^{-m}p_N((z\,d/dz)/N)$ applied to $P_N(\om z)$. The degree of $p_N$ is bounded by the maximum of the degrees of the fixed tests, which may depend on $m$. Each differentiation loses at most one order of vanishing. Thus the block still vanishes to order at least $\lfloor\eta N\rfloor-O_m(1)$ at $\om^{-1}$. On the disk of radius one about that point it is bounded by $C_m 2^N$ by the coefficient sum. Choose $0<\rho<1$ with $2\rho^\eta<1$. Factoring out the zero and using the maximum principle bounds it on the concentric disk of radius $\rho$ by $C'_m(2\rho^\eta)^N$. At step $m$ the scalar needed to cancel the current moment is fixed before choosing $N$. We take $N$ large enough that $cN$ exceeds the largest previous index, the lower absolute moment bounds hold after rescaling, and the rescaled supremum on the disk is at most $2^{-m}$. The radius $\rho$ is independent of $m$. The resulting block series converges normally there and on its intersection with the unit disk agrees with the original power series by absolute convergence. Shrink the disk to avoid $1$.

In either construction the radius of convergence is exactly one. The estimates give convergence on the closed disk. An extension through $1$ would have zero Taylor series there by \eqref{flatmom}, contrary to the surviving initial coefficient.
\end{proof}

\section{The counterexamples}\label{sc6}
\begin{proof}[Completion of Theorem~\ref{main}]
For any infinite $D$, choose a sign $\sigma\in\{1,-1\}$ so that $S=(\sigma D)\cap\{1,2,\ldots\}$ is infinite and has positive upper density if $\overline d(D)>0$. It suffices to treat the positive sign. The negative side reduces to this by $z\mapsto1/z$ and $D\mapsto-D$. Inversion is bi-Lipschitz on the curve, preserves \eqref{condW}, interchanges the radial extrema and conjugates the two approximation problems by composition.

Take $f$ from Lemma~\ref{flat} and put $Q(z)=z^{-1}f(1/z)$ on $|z|\ge1$. All derivatives of $f$ extend continuously to the closed disk and vanish at $1$ by \eqref{flatmom}, since falling factorials are polynomials. Taylor's formula along segments gives $|Q(z)|\le C_L |z-1|^L$ there near $1$ for every $L$. When $\overline d(D)>0$, $Q$ also extends across a small arc away from $1$. In that case make a smooth inward dent in the unit circle on that arc, shallow enough that the entire closed region of the dent lies in the extension domain. If $\overline d(D)=0$, leave the circle unchanged at this step.

On disjoint angular intervals $[h_j/2,h_j]$, with $h_j$ sufficiently small, $h_{j+1}<h_j/4$ and $h_j\le2^{-j}$, replace the unit radius by a continuous triangular wave from $1$ to $1+h_j$ and back, repeated $\lceil h_j^{-j-1}\rceil$ times. Keep these intervals away from the dent. This gives a positive continuous radial graph $\G$ about $0$. On the $j$th wave the distance to $1$ lies between $h_j/4$ and $2h_j$ and its length is comparable to $h_j^{-j}$ by total radial variation and the angular length bound. Thus \eqref{condW} holds at $1$. The lower bound for any fixed weight $|z-1|^m$ is a constant times $4^{-m} h_j^{m-j}$ on integrating over the wave. By flatness with $L=j+3$, we can choose each $h_j$ so that $\sup |Q|\le h_j^{j+2}$ on that wave. The wave integrals of $|Q|$ are $O(h_j^2)$, and the remaining arcs have bounded total length. Thus $\int_\G |Q|\dd\HH<\infty$. With a dent, $r_-<1<r_+$.

Define $d\mu=Q(z)\,dz/(2\pi i)$ on the positively oriented curve off $1$, with zero mass at $1$. For any fixed $n\in\Z$, truncate to finitely many waves, restoring circular arcs for the others. On this piecewise smooth contour the integral of $z^n Q(z)/(2\pi i)$ equals the Laurent coefficient $b_n$ (zero off $S$). Indeed dilate the truncated contour by $1+\epsilon$. The closed region between this contour and a sufficiently large circle lies in the domain of holomorphy of $Q$. Every point of this region with modulus at most one lies in the closed dent, where continuation was arranged. Cauchy's theorem moves the integral to the large circle, where the coefficient of $z^{-1}$ in $z^nQ(z)$ is $b_n$. Now let $\epsilon$ decrease to zero by continuity on a fixed finite-length contour. The omitted wave integrals tend to zero by absolute integrability and so do the replacement arc integrals. Hence $\int z^n\dd\mu=b_n$ for every $n$. This nonzero annihilator proves the claimed failures. The finite case follows from Theorem~\ref{exist}.
\end{proof}

\section{Examples and scope}\label{sc7}

\noindent\textbf{Infinite length can permit exactly one deletion.}
In the wave construction omit the dent and use $h_j=4^{-j}$ and $\lceil h_j^{-1}\rceil$ teeth in the $j$th interval. Each wave has length comparable to one, so the length is infinite while the integral of $|z-1|$ is finite. The minimum degree in Section~\ref{sc4} is one. Every single exponent can be removed and no two can be removed together. More generally, for any prescribed integer $k\ge1$, using $\lceil h_j^{-k}\rceil$ teeth gives wave lengths comparable to $h_j^{1-k}$. A polynomial of order $l$ at $1$ has finite weighted length precisely when $l\ge k$. This realizes each finite maximum $k$.

\medskip
\noindent\textbf{A single example with two different outcomes.}
Start with the superpolynomial wave counts of Section~\ref{sc6}, put in a smooth dent away from $1$, and copy the same changes on the antipodal arcs, keeping the modifications disjoint. The resulting centrally symmetric curve satisfies \eqref{condW} at $1$ with $r_-<1<r_+$. Removing all positive squares leaves a dense span by Theorem~\ref{main}. Removing all even indices leaves only odd functions, so even the constant one has distance one from the retained span. Nevertheless, Theorem~\ref{exist} gives a removable set of upper density one on this very curve.

\paragraph{Acknowledgment of AI assistance.}
The text was generated primarily by OpenAI's ChatGPT, which was also used to develop and check the arguments.


\begin{thebibliography}{10}
\small\raggedright
\setlength{\itemsep}{3pt}
\bibitem{HL} W. K. Hayman and E. F. Lingham, \emph{Research Problems in Function Theory}, \href{https://doi.org/10.1007/978-3-030-25165-9}{Fiftieth Anniversary Edition, Springer, 2019}. See Problem~7.18 and Update~7.18 in \href{https://arxiv.org/abs/1809.07200v2}{arXiv:1809.07200v2}.
\bibitem{Walsh} J. L. Walsh, Über die Entwicklung einer Funktion einer komplexen Veränderlichen nach Polynomen, \emph{Math. Ann.} \textbf{96} (1927), 437--450. \href{https://doi.org/10.1007/BF01209180}{doi:10.1007/BF01209180}.
\bibitem{KP} J. Korevaar and P. Pfluger, Spanning sets of powers on wild Jordan curves, \emph{Indagationes Mathematicae (Proceedings)} \textbf{77} (1974), 293--305. \href{https://doi.org/10.1016/1385-7258(74)90020-1}{doi:10.1016/1385-7258(74)90020-1}.
\bibitem{KA} J. Korevaar and H. Alexander, Approximation on wild Jordan curves, \emph{J. London Math. Soc.} (2) \textbf{13} (1976), 317--322. \href{https://doi.org/10.1112/jlms/s2-13.2.317}{doi:10.1112/jlms/s2-13.2.317}.
\bibitem{Fabry} E. Fabry, Sur les points singuliers d'une fonction donnée par son développement en série et l'impossibilité du prolongement analytique dans des cas très généraux, \emph{Ann. Sci. École Norm. Sup.} (3) \textbf{13} (1896), 367--399. \href{https://doi.org/10.24033/asens.431}{doi:10.24033/asens.431}.
\bibitem{Wermer} J. Wermer, Solution to Problem~4687 (Nonrectifiable simple closed curve), in Advanced Problems and Solutions, \href{https://doi.org/10.2307/2309616}{\emph{Amer. Math. Monthly} \textbf{64} (1957), 372}.
\bibitem{Pietz} K. C. Pietz, \href{https://msp.org/pjm/1975/58-2/pjm-v58-n2-p29-s.pdf}{Cauchy transforms and characteristic functions}, \href{https://doi.org/10.2140/pjm.1975.58.563}{\emph{Pacific J. Math.} \textbf{58} (1975), 563--568}.
\bibitem{Wang} James Li-Ming Wang, Approximation on boundary sets, \emph{Canad. Math. Bull.} \textbf{22} (1979), 377--379. \href{https://doi.org/10.4153/CMB-1979-049-1}{doi:10.4153/CMB-1979-049-1}.
\bibitem{Polya} G. P\'olya, Untersuchungen \"uber L\"ucken und Singularit\"aten von Potenzreihen, \emph{Math. Z.} \textbf{29} (1929), 549--640. \href{https://doi.org/10.1007/BF01180553}{doi:10.1007/BF01180553}.
\bibitem{EoM} \href{https://encyclopediaofmath.org/wiki/Fabry_theorem?oldid=58778}{Fabry theorem}, \emph{Encyclopedia of Mathematics}, online edition.
\end{thebibliography}
\end{document}